\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem*{remark*}{Remark}
\newcommand{\T}{\mathbb R/\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Sg}{\mathfrak S}

\newcommand{\ph}{\varphi}
\newcommand{\dd}{\mathrm d}
\title{Asymptotics for Odd Moments of the\\Hardy--Littlewood Singular Series\\[0.6ex]\large Bidirectional Weighted Resonance Elimination}
\hypersetup{pdftitle={Asymptotics for Odd Moments of the Hardy-Littlewood Singular Series},pdfauthor={Giedrius Keraitis},pdfsubject={Analytic number theory; centered singular series},pdfkeywords={Hardy-Littlewood singular series, odd moments, rational resonances, relative divisors, reduced residues}}
\author{Giedrius Keraitis}
\date{12 December 2026\\\small Preprint, version S5.2 (Hexagon deposit of 22 December 2026; mathematical content unchanged)\\\small Zenodo DOI: \href{https://doi.org/10.5281/zenodo.25134158}{10.5281/zenodo.25134158}}
\begin{document}
\maketitle
\begin{abstract}
Let $R_k(h)$ be the sum of the centered Hardy--Littlewood singular series over ordered $k$-tuples of distinct shifts in $[1,h]$. We establish a power saving for the absolute weighted mass of indecomposable rational resonances of every fixed order $k\ge4$, for squarefree moduli with prime factors at most a fixed power of $h$. The key ingredients are a uniform spacing estimate with redistributed relative-divisor weights, partial-sum denominator bounds, and a bidirectional ordering argument using a connected graph of large relative divisors. We then prove the factorization
\[
R_{2m+1}(h)=\frac{(2m+1)!}{3!2^{m-1}(m-1)!}R_3(h)R_2(h)^{m-1}
+O_{m,\varepsilon}(h^{m-\eta_m+\varepsilon})
\]
for every fixed $m\ge2$ and some $\eta_m>0$. Together with known second- and third-order asymptotics, this yields Conjecture 1.2 in the November 2026 version of de la Bret\`eche's preprint. The structural estimate uses no hypothesis on primes and no cancellation of M\"obius signs. The spectral saving is polynomial in odd order, and for every fixed even order it is at least $1/16$, independent of the order in the exponent. This improves the classical even-order errors and yields explicit odd-moment asymptotics for reduced residues modulo squarefree moduli containing every prime up to $h/\log h$, where $h$ is the interval length, with prime factors bounded by a fixed power of $h$.
\end{abstract}

\section{Introduction and main results}
For a finite set $D$ of distinct integers, write $\nu_p(D)$ for the number of residue classes modulo $p$ represented by $D$. Define
\[
\Sg(D)=\prod_p\left(1-\frac{\nu_p(D)}p\right)
             \left(1-\frac1p\right)^{-|D|},\qquad \Sg(\varnothing)=1,
\]
and its centered version
\[
\Sg_0(D)=\sum_{J\subseteq D}(-1)^{|D|-|J|}\Sg(J).
\]
For an integer $h\ge3$, put
\[
R_k(h)=\sum_{\substack{1\le d_1,\ldots,d_k\le h\\d_i\ne d_j\ (i\ne j)}}
       \Sg_0(\{d_1,\ldots,d_k\}).
\]
The sum is over ordered tuples. Gallagher's mean-value theorem \cite{Gallagher} is a classical starting point for the study of the (uncentered) singular series. For the centered sums, Montgomery and Soundararajan \cite{MS} proved asymptotics for even $k$, including
\begin{equation}\label{eq:R2}
R_2(h)=-h\log h+A_2h+O_\varepsilon(h^{1/2+\varepsilon}),\qquad A_2=2-\gamma-\log(2\pi).
\end{equation}
For odd orders, the conjectured scale $h^{(k-1)/2}(\log h)^{(k+1)/2}$ was discussed by Lemke Oliver and Soundararajan \cite{LOS} and Kuperberg \cite{Kuperberg}. Kuperberg proved a third-order bound with the correct power of $h$ and investigated the corresponding function-field problem. Bloom and Kuperberg \cite{BK} subsequently obtained upper bounds of order $h^{(k-1)/2}$ up to logarithmic factors for every fixed odd $k\ge3$. De la Bret\`eche \cite[Theorem 1.1, version 2]{dlB} proved
\begin{equation}\label{eq:R3}
R_3(h)=\frac94h(\log h)^2+O\bigl(h\log h(\log\log h)^{12}\bigr)
\end{equation}
and conjectured the corresponding asymptotic for every fixed odd order. In his notation, the constant for order $2m+1$ is $\frac34(2m+1)m\mu_{2m}$, with $\mu_{2m}=(2m)!/(2^m m!)$. His discussion immediately after Conjecture 1.2 explicitly predicts the factorization into one triple and $m-1$ pairs, with coefficient $\binom{2m+1}{3}\mu_{2m-2}$. The contribution of the present work is a proof of this predicted factorization with a power-saving error, via an absolute estimate for indecomposable weighted resonances.

\begin{theorem}\label{thm:main}
For each fixed integer $m\ge2$ there is $\eta_m>0$ such that, for every $\varepsilon>0$,
\begin{equation}\label{eq:structural}
R_{2m+1}(h)=\frac{(2m+1)!}{3!2^{m-1}(m-1)!}R_3(h)R_2(h)^{m-1}
+O_{m,\varepsilon}(h^{m-\eta_m+\varepsilon}).
\end{equation}
One may take $\eta_2=1/12$ and $\eta_m=1/[4(2m+1)^2]$ for $m\ge3$. Consequently, for every fixed $m\ge1$,
\begin{equation}\label{eq:asymptotic}
\begin{split}
R_{2m+1}(h)={}&(-1)^{m-1}\frac{3(2m+1)!}{2^{m+2}(m-1)!}h^m(\log h)^{m+1}\\
&+O_m\bigl(h^m(\log h)^m(\log\log h)^{12}\bigr)
\end{split}
\end{equation}
as $h\to\infty$ through the integers.
\end{theorem}
The case $m=1$ of \eqref{eq:asymptotic} is the cited result of de la Bret\`eche; the assertion proved here concerns $m\ge2$. Thus Theorem~\ref{thm:main} proves the odd-order asymptotic predicted in Conjecture~1.2 of the November 2026 version of \cite{dlB}, with its leading coefficient $\frac34(2m+1)m\mu_{2m}$, for every fixed $m\ge2$. The conjectured asymptotic, the third-order asymptotic and the heuristic that one triple and $m-1$ pairs dominate are due to de la Bret\`eche; the contribution here is the proof of the factorization with a power-saving error.

\begin{remark*}[Versions of the cited constant]
The first arXiv version of \cite{dlB} (October 2024) states $R_3(h)\sim\frac92h(\log h)^2$ in its Theorem~1.1, and the coefficient $\frac32(2k+1)k\mu_{2k}$ in its Conjecture~1.2. The version dated 4 November 2026 states $\frac94$ and $\frac34(2k+1)k\mu_{2k}$, with the same definition of $R_k(h)$ as a sum over ordered tuples of distinct shifts. The introduction of \cite{BK} quotes the earlier constant $\frac92$. All constants in the present paper are derived from the later version, and Theorem~\ref{thm:main} does not depend on this choice: the structural identity \eqref{eq:structural} involves only $R_3(h)$ and $R_2(h)$ themselves, and the numerical coefficient in \eqref{eq:asymptotic} is obtained by inserting \eqref{eq:R3}.
\end{remark*}

\textbf{Fifth-order consequence.} Put $M_2(h)=-h\log h+A_2h$, with $A_2$ as in \eqref{eq:R2}. Equations \eqref{eq:R2} and \eqref{eq:R3} give $R_2(h)-M_2(h)=O_\varepsilon(h^{1/2+\varepsilon})$ and $R_3(h)=O(h(\log h)^2)$. Hence $10(R_2(h)-M_2(h))R_3(h)=O_\varepsilon(h^{3/2+\varepsilon})$, by absorbing the logarithms into the exponent allowance. Substituting in \eqref{eq:structural} at $m=2$, where $\eta_2=1/12$, yields
\[
R_5(h)=10(-h\log h+A_2h)R_3(h)+O_\varepsilon(h^{23/12+\varepsilon}).
\]
The $R_2$ replacement therefore retains the structural power saving. The available bound for $R_3(h)-\frac94h(\log h)^2$ gives a larger remainder when the leading term for $R_3$ is also substituted.

\begin{corollary}\label{cor:even}
For every fixed integer $m\ge2$ and every $\varepsilon>0$,
\begin{equation}\label{eq:evenstruct}
R_{2m}(h)=\frac{(2m)!}{2^m m!}R_2(h)^m+O_{m,\varepsilon}(h^{m-\xi_m+\varepsilon}),
\end{equation}
where $\xi_2=2/3$, $\xi_3=17/60$, and $\xi_m=1/16$ for $m\ge4$. In particular,
\[
R_4(h)=3R_2(h)^2+O_\varepsilon(h^{4/3+\varepsilon}).
\]
\end{corollary}
The leading even-order asymptotics are classical \cite{MS}. Substituting \eqref{eq:R2} into \eqref{eq:evenstruct} gives, for fixed $m\ge2$,
\[
R_{2m}(h)=\frac{(2m)!}{2^m m!}(-h\log h+A_2h)^m
+O_{m,\varepsilon}(h^{m-\min(\xi_m,1/2)+\varepsilon}).
\]
The cap at $1/2$ records the error of the second-order asymptotic; the stronger fourth-order estimate with the exact $R_2$ is not affected. These errors improve the exponent $1/(7k)$ in \cite[Theorem 2]{MS} for every fixed even $k=2m\ge4$, and address the even-order error problem discussed in \cite[Section 4.2]{BK}. No uniformity of the implied constants in $m$ is claimed.

The analytic input is a bound for an absolute spectral sum, stated below. Set $e(t)=\exp(2\pi it)$, $E_h(t)=\sum_{d=1}^h e(dt)$, and let $\|t\|$ denote distance to the nearest integer. For a squarefree positive integer $q$, let $\mathcal A_q$ be the set of nonzero elements of $\T$ whose reduced denominator divides $q$. Write each $\alpha\in\mathcal A_q$ as $a/r$ in reduced form, and put
\[
c_h(\alpha)=\frac{\mu(r)}{\ph(r)} E_h(\alpha).
\]
A tuple $(\alpha_1,\ldots,\alpha_k)$ is called an \emph{indecomposable resonance} if its total sum is zero in $\T$ and no nonempty proper subtuple has sum zero in $\T$. Define
\[
N_k(h;q)=\sum_{\substack{\alpha_1,\ldots,\alpha_k\in\mathcal A_q\\
                  \text{indecomposable resonance}}}
                 \prod_{i=1}^k|c_h(\alpha_i)|.
\]

\begin{theorem}\label{thm:spectral}
Fix $C>0$ and an integer $k\ge3$. For integers $h\ge3$, uniformly for squarefree $q$ with every prime factor $p\le h^C$, and for each $\varepsilon>0$,
\begin{equation}\label{eq:low}
\begin{aligned}
N_3(h;q)&\ll_{C,\varepsilon}h^{1+\varepsilon},&
N_4(h;q)&\ll_{C,\varepsilon}h^{4/3+\varepsilon},\\
N_5(h;q)&\ll_{C,\varepsilon}h^{23/12+\varepsilon},&
N_6(h;q)&\ll_{C,\varepsilon}h^{163/60+\varepsilon}.
\end{aligned}
\end{equation}
For $k\ge7$,
\begin{equation}\label{eq:high}
N_k(h;q)\ll_{k,C,\varepsilon}h^{\lfloor k/2\rfloor-\sigma_k+\varepsilon},\qquad
\sigma_k=\begin{cases}1/(4k^2),&k\text{ odd},\\1/16,&k\text{ even}.\end{cases}
\end{equation}
\end{theorem}
The relative-divisor parametrization, congruence elimination and rational fraction counting have substantial precedents, in particular \cite{MV,MS,BK}. For related uses of relative divisors in unit-fraction problems see Elsholtz and Planitzer \cite{EP}, and for rational additive-energy estimates see Bloom and Maynard \cite{BM}. The present proof combines a weighted spacing estimate with partial-sum denominator bounds and a choice between opposite vertex orders. This gives a saving in the absolute sum over indecomposable configurations, rather than a bound on all unweighted rational solutions. The constants need not be uniform in the order $k$.

\section{A uniform spacing estimate}
We use the convention $\ph(1)=1$ and regard the unique residue modulo $1$ as reduced. Mertens' estimate implies, uniformly for $D\mid q$,
\begin{equation}\label{eq:mertens}
\frac{D}{\ph(D)}\le\frac q{\ph(q)}\ll_C\log h.
\end{equation}
Throughout, all moduli in the weighted estimates below are squarefree.

\begin{lemma}[Shifted fractions]\label{lem:spacing}
Let $C,K>0$ be fixed, with $K$ a positive integer, and let $h$ and $q$ satisfy the assumptions of Theorem~\ref{thm:spectral}. Let $D\mid q$, let $h^{-1}\le\delta\le1$, and let $J\subseteq\T$ be an arc of length at most $c\delta$ for a fixed constant $c$. For $B\ge1$,
\begin{multline}\label{eq:spacing}
\sum_{\substack{F\mid q,\ (D,F)=1\\DF^2\ge B}}
\frac{K^{\omega(F)}}{\ph(D)\ph(F)^2}
\#\left\{b\bmod DF:(b,DF)=1,\ \frac b{DF}\in J\right\}\\
\ll_{C,K,c,\varepsilon} h^\varepsilon(\delta+B^{-1}).
\end{multline}
Here $\omega(F)$ counts distinct prime factors. The estimate is uniform in $D$, $\delta$, $J$, $B$, and $q$ subject to its prime-factor restriction.
\end{lemma}
\begin{proof}
For $F\le h$, partition $F$ into dyadic ranges $G\le F<2G$. For two distinct reduced fractions with denominators $DF_1$ and $DF_2$ in a single range, their distance on $\T$ is at least $(DF_1F_2)^{-1}\ge(4DG^2)^{-1}$: the numerator of their difference after clearing denominators is a nonzero integer modulo $DF_1F_2$. Distinct pairs $(F,b\bmod DF)$ give distinct reduced fractions (including the unique fraction for $DF=1$). The number in $J$ is therefore $O_c(1+\delta DG^2)$. For fixed $K$ and any $\eta>0$, $K^{\omega(F)}\ll_{K,\eta} F^\eta$. Together with \eqref{eq:mertens}, the weight of the range is at most
\[
\ll_{C,K,c,\eta} h^\eta(\log h)^3
\left(\delta+\frac{1}{DG^2}\right).
\]
A nonempty range with $DF^2\ge B$ has $DG^2\ge B/4$. There are $O(\log h)$ ranges, so the total contribution from $F\le h$ satisfies \eqref{eq:spacing}, on choosing $\eta<\varepsilon$ and absorbing logarithms.

For $F>h$, the number of residues in $J$ is $O_c(1+\delta DF)=O_c(\delta DF)$, since $\delta\ge h^{-1}$. On dropping the restriction $DF^2\ge B$ and enlarging the sum over $F$, this contribution is at most
\[
\ll_c\delta\frac{D}{\ph(D)}
\prod_{p\mid q}\left(1+\frac{Kp}{(p-1)^2}\right)
\ll_{C,K,c}\delta(\log h)^{K+1}.
\]
The last bound follows from $Kp/(p-1)^2=K/p+O_K(p^{-2})$ and Mertens' estimate. This proves the lemma.
\end{proof}

\section{CRT atoms and sequential weights}
Fix an integer $k\ge3$ and write $[k]=\{1,\ldots,k\}$. In a resonance with reduced denominators $r_i\mid q$, let $g_I$ be the product of those primes which divide exactly the denominators with indices in $I\subseteq[k]$. These integers are pairwise coprime. A prime cannot divide precisely one denominator of a resonance: its local coordinate would have to vanish despite the reducedness of that fraction. Thus we need only atoms with $|I|\ge2$, and
\begin{equation}\label{eq:atoms}
r_i=\prod_{I\ni i} g_I.
\end{equation}
All unused atom labels carry $g_I=1$. The Chinese remainder theorem in the additive group $\T$ yields the unique representation
\begin{equation}\label{eq:crt}
\alpha_i=\sum_{I\ni i}\frac{b_{i,I}}{g_I}\pmod 1,
\qquad (b_{i,I},g_I)=1,
\end{equation}
where each $b_{i,I}$ is a residue modulo $g_I$; if $g_I=1$ the coordinate is zero. The resonance condition is equivalent to
\begin{equation}\label{eq:local}
\sum_{i\in I}b_{i,I}=0\pmod {g_I}\quad (|I|\ge2).
\end{equation}
Conversely, an admissible atom system and reduced local residues satisfying \eqref{eq:local} give a resonance via \eqref{eq:crt}; we retain only those with nonzero $\alpha_i$ and with the required indecomposability. Thus the representation does not introduce any undercounting.

Fix an ordering $v_1,\ldots,v_k$ of $[k]$. At a given vertex $i=v_j$, an atom containing $i$ is called new if this is its first occurrence, intermediate if it has appeared earlier and will appear later, and final if this is its last occurrence. The first and last occurrences are distinct because $|I|\ge2$. Let $F_i$ be the product of new atoms at $i$, and $D_i$ the product of intermediate atoms at $i$. Empty products are $1$. The total denominator weight is exactly
\begin{equation}\label{eq:weight}
\prod_{i=1}^k\ph(r_i)^{-1}
=\prod_{i=1}^k\frac1{\ph(D_i)\ph(F_i)^2}.
\end{equation}
Indeed, an atom occurring at $m$ vertices contributes exponent $2$ at its first occurrence, exponent $1$ at each of its $m-2$ intermediate occurrences, and exponent $0$ at its last occurrence. Its total exponent is $m$, as required by \eqref{eq:atoms}.

When processing vertices in order, at the beginning of vertex $i$ all intermediate and final atoms are fixed, as are their previous residues. The final-atom residues at $i$ are determined uniquely by \eqref{eq:local}; if not reduced, the history is inadmissible. The sum of those residues gives a known shift $\beta_i\in\T$. For the other atoms, CRT groups all free residues into one reduced fraction
\begin{equation}\label{eq:free}
\alpha_i=\beta_i+\frac{b}{D_iF_i}\pmod1,\qquad(b,D_iF_i)=1.
\end{equation}
For each admissible choice of new atom integers and of $b$, these free residues are uniquely determined. There are at most $K^{\omega(F_i)}$ choices of the new labeled atoms with product $F_i$, where one may take $K=2^k$. This counts assignments of its primes to the new atom labels; restrictions from earlier assignments only reduce the count. The fixed $D_i$ and new $F_i$ are coprime divisors of $q$.

\begin{lemma}[Fixed-threshold summation]\label{lem:threshold}
Fix a vertex ordering and numbers $s_i\in[0,1]$ and $u_i\ge0$ (for $i\ne v_k$), independent of the atom choices. Suppose that a class of resonances satisfies
\begin{equation}\label{eq:boxes}
\|\alpha_i\|\le h^{-s_i},\qquad |E_h(\alpha_i)|\le c_0 h^{s_i}
\end{equation}
for a fixed constant $c_0$, and also
\begin{equation}\label{eq:threshold}
D_iF_i^2\ge h^{s_i-u_i}\qquad(i\ne v_k).
\end{equation}
Then the total absolute weight of this class is at most
\[
\ll_{C,k,c_0,\varepsilon}h^{s_{v_k}+\sum_{i\ne v_k}u_i+\varepsilon}.
\]
The conclusion remains uniform when the $s_i$ and $u_i$ vary with $h$ subject to these restrictions.
\end{lemma}
\begin{proof}
For each fixed history through vertex $v_{j-1}$, the sum of the weights at $v_j=i\ne v_k$ over the admissible next choices is bounded by the left side of \eqref{eq:spacing} multiplied by $c_0 h^{s_i}$. Here $D=D_i$, $\delta=h^{-s_i}$, $B=\max(1,h^{s_i-u_i})$, and $J$ is the translate by $-\beta_i$ of the arc $\{\alpha:\|\alpha\|\le\delta\}$. In particular, the bound is $O(h^{u_i+\varepsilon/k})$ (apply Lemma~\ref{lem:spacing} with exponent $\varepsilon/k$). Indeed,
\[
h^{s_i}(h^{-s_i}+B^{-1})=1+\min(h^{s_i},h^{u_i})\le2h^{u_i}.
\]
The bound is valid for each history, not just for its average. For a fixed admissible history, the allowed next choices form a subset of the choices counted in the spacing lemma: we may discard coprimality with previously assigned atoms that do not divide $D_i$, while retaining $(D_i,F_i)=1$; we may also discard the reducedness tests on forced final residues. The shift $\beta_i$ remains fixed by the history. All actual choices are counted with their original nonnegative weights. We retain the bounds on the current frequency and the current threshold, and need not impose future restrictions in this one-step majorant.

At vertex $v_k$ there are neither new nor intermediate atoms: all residues there are forced. Its weight is at most $c_0h^{s_{v_k}}$, or zero if the forced choice is inadmissible. Start with this bound for every history through $v_{k-1}$. Induct backwards on $j$: given a bound for the sum of all admissible completions after $v_j$, uniform in the history through $v_j$, multiply it by the uniform upper bound for the sum of next-choice weights at $v_j$. This is valid even if the completions are subject to additional global restrictions. In particular, at each backward step we first replace the completion sum by its uniform bound, and only then group the new labeled atoms by $F_i$, allowing at most $K^{\omega(F_i)}$ assignments. We never replace individual atom systems by their product while a later sum still depends on those individual atoms. All one-step majorants are taken separately for admissible histories, so the discarded restrictions need not define valid CRT systems at subsequent vertices. Applying this until the empty history proves the assertion, using \eqref{eq:weight} to identify the product of vertex weights with the desired absolute spectral weight. All sums are finite.
\end{proof}

\section{Partial-sum denominators and ordering}
For a nonempty proper set $U\subset[k]$ let
\[
G_U=\prod_{\substack{I\cap U\ne\varnothing\\I\cap U^c\ne\varnothing}}g_I.
\]
In an indecomposable resonance, the sum $\alpha_U=\sum_{i\in U}\alpha_i$ is nonzero modulo $1$. Its denominator divides $G_U$: in \eqref{eq:crt} the atoms lying entirely in $U$ cancel by \eqref{eq:local}, and the remaining atoms contributing to the sum cross the cut. In a box satisfying \eqref{eq:boxes}, with $b_U=\min_{i\in U}s_i$, this gives
\begin{equation}\label{eq:cut}
G_U^{-1}\le\|\alpha_U\|\le\sum_{i\in U}\|\alpha_i\|\le k h^{-b_U},
\qquad \log_h G_U\ge b_U-\log_h k.
\end{equation}
Write $z_I=\log_h g_I\ge0$. For a given ordering, the effective mass at vertex $i$ (denoted by $c_i$, distinct from the Fourier coefficient $c_h(\alpha)$) is
\[
c_i=\log_h(D_i F_i^2)=2\sum_{I\text{ new at }i}z_I+
\sum_{I\text{ intermediate at }i}z_I.
\]
We choose the order backwards. Let $a=\min_i s_i$ and choose $v_k$ with $s_{v_k}=a$. Suppose a nonempty suffix of the order is fixed, and $U$ is the set of $m$ remaining vertices. For each candidate $i\in U$, write $c_i(U)$ for the mass it would receive if it were the last vertex of $U$. This value is determined by $U$ and the atom integers, regardless of the ordering of $U\setminus\{i\}$. More explicitly, writing $S=[k]\setminus U$, an atom $I\ni i$ is new if $I\cap(U\setminus\{i\})=\varnothing$ and $I\cap S\ne\varnothing$, intermediate if both intersections are nonempty, and final if $I\cap S=\varnothing$. These conditions depend only on the two sets, not on their internal ordering. Hence the mass of a vertex chosen in the backward procedure is fixed permanently.

A crossing atom $I$ with $|I\cap U|=1$ is new at the sole candidate belonging to it and contributes $2z_I$ there. If $|I\cap U|\ge2$, it is intermediate at each of its candidates and contributes $z_I$ at each. Atoms lying wholly in $U$ are final at a candidate belonging to them; atoms outside $U$ contribute nothing. Thus
\begin{equation}\label{eq:mass}
\sum_{i\in U}c_i(U)\ge2\log_h G_U\ge 2 b_U-2\log_h k.
\end{equation}

\begin{lemma}[Backward ordering]\label{lem:order}
For every indecomposable resonance satisfying \eqref{eq:boxes}, there exists an ordering with $s_{v_k}=a$ such that, with $\rho=2\log_h k$,
\[
(s_{v_m}-c_{v_m})_+\le \frac{m-1-a}{m}+\rho\quad(2\le m\le k-1),
\qquad (s_{v_1}-c_{v_1})_+\le\rho.
\]
\end{lemma}
\begin{proof}
When $m=|U|\ge2$, if some $c_i(U)\ge s_i$, choose that vertex. Otherwise all losses $s_i-c_i(U)$ are positive. As $\sum_{i\in U}s_i\le b_U+m-1$, \eqref{eq:mass} implies their sum is at most $m-1-b_U+2\log_h k$. At least one loss is no larger than their average, which is at most $(m-1-a)/m+\rho$. Choose that vertex to be $v_m$ and proceed backwards. Its effective mass is unchanged by the subsequent choice of the earlier vertices. If $m=1$, all atoms containing the remaining vertex are new, so $c_i(U)=2\log_h r_i\ge2s_i-2\log_h k$ by \eqref{eq:cut} for a singleton. The last loss is at most $\rho$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:low}]
Use the geometric-series estimate $|E_h(\alpha)|\ll\min(h,\|\alpha\|^{-1})$. Partition each frequency coordinate into $O(\log h)$ dyadic ranges of its distance to zero, with the innermost range $\|\alpha\|\le h^{-1}$. Each range lies in a box of the form \eqref{eq:boxes} for some $s_i\in[0,1]$ and a fixed $c_0$. Explicitly, use $\|\alpha\|\le h^{-1}$ and the nonempty ranges
\[
2^{j-1}/h<\|\alpha\|\le \min(1/2,2^j/h)\quad(j\ge1).
\]
Set $\delta=h^{-1}$ for the first range and $\delta=\min(1,2^j/h)$ for the others, with $s_i=-\log_h\delta$. All non-innermost ranges have distance at least $\delta/2$, so the stated bound for $E_h$ follows.

In each box and each indecomposable tuple, Lemma~\ref{lem:order} supplies an ordering. Cover by at most $k!$ classes, one for each order, with the fixed thresholds
\[
u_{v_1}=\rho,\qquad u_{v_m}=\frac{m-1-a}{m}+\rho\quad(2\le m\le k-1).
\]
These are nonnegative and depend on the box and order, not on the atom integers. The bounds on the positive losses ensure \eqref{eq:threshold}. Consequently Lemma~\ref{lem:threshold} applies without treating the adaptive ordering as a fixed order inside a conditional sum.

Since $h^{(k-1)\rho}=k^{2(k-1)}$ is constant for fixed $k$, the exponent before absorbing dyadic logarithms is
\[
\mathcal B_k(a)=a+\sum_{m=2}^{k-1}\frac{m-1-a}{m}.
\]
For $0\le a\le1$, its values and maxima in the four cases are
\[
\begin{array}{c|c|c}
k & \mathcal B_k(a)&\max_{[0,1]}\mathcal B_k\\ \hline
3 &(1+a)/2&1\\
4 &(7+a)/6&4/3\\
5 &(23-a)/12&23/12\\
6 &(163-17a)/60&163/60.
\end{array}
\]
The fixed number of orders and the $O((\log h)^k)$ boxes are absorbed into $h^\varepsilon$ by applying the preceding lemma with a smaller exponent. This proves all four assertions.
\end{proof}

\section{Bidirectional ordering for arbitrary fixed orders}
We continue with the dyadic boxes defined in the preceding proof. In particular $h^{-s_i}$ is comparable, within a factor of two, to $\max(h^{-1},\|\alpha_i\|)$, and $0\le s_i\le1$. For any permutation $\pi$ of the vertices, let $c_i(\pi)$ denote the mass assigned to vertex $i$ and put
\[
x_i=\log_h r_i,\qquad \ell_i(\pi)=(s_i-c_i(\pi))_+.
\]
Since the fraction $\alpha_i$ is nonzero and reduced, $r_i^{-1}\le\|\alpha_i\|\le h^{-s_i}$, so $x_i\ge s_i$. In particular the loss at the final vertex is its $s_i$ (all atoms there are final).

\begin{lemma}[Reversal invariant]\label{lem:reverse}
If $\bar\pi$ is the reverse of $\pi$, then
\[
c_i(\pi)+c_i(\bar\pi)=2x_i,\qquad
\ell_i(\pi)\ell_i(\bar\pi)=0.
\]
\end{lemma}
\begin{proof}
On reversal, the first and last occurrences of any atom are interchanged and intermediate occurrences remain intermediate. The two assigned masses therefore add to twice the atom's mass at each vertex containing it. Summing gives the first identity. Since $x_i\ge s_i$, the two masses cannot both be strictly less than $s_i$, giving the second identity. In particular one order has at most $\lfloor k/2\rfloor$ strictly positive losses, and $\sum_i(\ell_i(\pi)+\ell_i(\bar\pi))\le\sum_i s_i$.
\end{proof}

Acyclic orientations with prescribed or controlled sources and sinks are classical in graph theory; see, for example, \cite{Atallah,GS}. Reversal of oriented cuts and paths also has a substantial literature \cite{Backman}. The following elementary statement is tailored to the loss function of Lemma~\ref{lem:reverse}; we give its full proof rather than relying on any graph-orientation theorem.

\begin{lemma}[Source--sink ordering]\label{lem:graph}
Let $G$ be a connected simple graph on $k\ge6$ vertices, and let $m=\lfloor k/2\rfloor$. Suppose that for each vertex order $\pi$ there are losses $0\le\ell_i(\pi)\le1$ with $\ell_i(\pi)\ell_i(\bar\pi)=0$. Orient each edge from the earlier to the later vertex. Assume every sink has positive loss, and every nonsink has loss at most $1-\tau$, where $0<\tau\le1$. Then some order satisfies $\sum_i\ell_i(\pi)\le m-\tau$.
\end{lemma}
\begin{proof}
Choose an order with a unique source by starting at one vertex and repeatedly adding a vertex adjacent to an already chosen vertex. Every vertex other than the first has an earlier neighbor. Write $t$ for the number of sinks.

If $t<m$, both this order and its reverse have fewer than $m$ sinks (the reverse has one sink). By the reversal condition, one of these orders has at most $m$ vertices of positive loss. If there are fewer than $m$, the sum is at most $m-1$; otherwise at least one of the $m$ is a nonsink and the sum is at most $m-\tau$.

If $t>m$, the reverse has at most $k-t\le m$ positive losses because all original sinks have positive loss. Its only sink is the original source. Since $m\ge3$, the same argument gives the saving.

It remains to consider $t=m$. In the initial acyclic orientation, every vertex reaches a sink (a sink reaches itself via a path of length zero). Every vertex is reachable from the unique source, by following incoming edges backwards. Pick a sink $v$, and let $W$ be the set of vertices whose set of reachable sinks is exactly $\{v\}$. This set contains $v$ and excludes the original source, because $t=m\ge3$. Any edge from $W$ to its complement in the original orientation would make another sink reachable, so every crossing edge points into $W$. Every vertex of $W$ other than $v$ has a directed path in $W$ to $v$.

Move all vertices of $W$ to the beginning of the order, in reverse of their original relative order, preserving the relative order of the complement. All edges inside $W$ reverse, all crossing edges reverse, and all edges inside its complement are unchanged. The original unique sink of the induced orientation on $W$ becomes its unique source; every other vertex of $W$ had an outgoing edge inside $W$ on its path to $v$, which now becomes an incoming edge inside $W$, so $W$ contains exactly one source of the new order. Each vertex of $W$ originally had at least one incoming edge, since the global source is outside $W$; that edge now points outwards. Thus no vertex of $W$ is a sink. Outside $W$, every original nonsink has a path to a sink other than $v$. Such a path stays outside $W$, so it has an outgoing edge within the complement that is preserved. Original sinks outside $W$ remain sinks. There are exactly $m-1$ sinks in the new order. Outside $W$, no incoming edge has been removed (all crossing edges originally pointed into $W$), so there is at most one source there. Hence the new order has at most two sources. Its reverse has at most two sinks. As $m\ge3$, both orders have fewer than $m$ sinks. The same loss argument as in the case $t<m$ now applies to these two orders.
\end{proof}

\begin{lemma}[Power saving in the ordering budget]\label{lem:allorder}
Let $k\ge6$ be fixed, $m=\lfloor k/2\rfloor$, and $\tau_k=1/(2k^2)$. For every indecomposable resonance in a dyadic box, some ordering satisfies
\[
\sum_i\ell_i(\pi)\le m-\tau_k
\]
for all sufficiently large $h$ (depending only on $k$).
\end{lemma}
\begin{proof}
Write $a=\min_i s_i$. First suppose $a\le1/4$. The largest distance $t_1=\max_i\|\alpha_i\|$ and second largest distance $t_2$ satisfy $t_1\le(k-1)t_2$ by the triangle inequality in $\T$, since each frequency equals minus the sum of the others. The two largest values of $\max(h^{-1},\|\alpha_i\|)$ are likewise comparable by a factor $k-1$. The dyadic convention implies that the second smallest $s_i$ is at most $a+\log_h(2k)$. Thus $\sum_i s_i\le k-2+2a+O_k(1/\log h)$. By Lemma~\ref{lem:reverse}, one order of any reversed pair has loss at most half this sum. For even $k$ the bound is $m-3/4+O_k(1/\log h)$, and for odd $k$ it is $m-1/4+O_k(1/\log h)$. Both imply the assertion for sufficiently large $h$.

Now suppose $a>1/4$. Put $w_{ij}=\sum_{I\supseteq\{i,j\}}z_I$ for $i\ne j$. These pair weights satisfy
\[
\sum_{i\in U,\ j\notin U} w_{ij}=\sum_{I\text{ crossing }U}|I\cap U||I\cap U^c|z_I\ge\log_h G_U.
\]
Join $i,j$ when $w_{ij}\ge\tau_k$. If the graph were disconnected, some cut would give $\log_hG_U\le |U||U^c|\tau_k\le1/8$, contradicting \eqref{eq:cut} for large $h$. If $i$ has a later neighbor $j$, every common atom is new or intermediate, so $c_i\ge w_{ij}\ge\tau_k$. At a sink, every atom contributing positive mass has a later vertex, so $c_i\le2\sum_{j\text{ later}}w_{ij}\le 2(k-1)\tau_k=(k-1)/k^2<1/4$. Thus each sink has positive loss. Lemmas~\ref{lem:reverse} and \ref{lem:graph} yield the assertion.
\end{proof}

\begin{lemma}[Even-order loss budget]\label{lem:evenorder}
For fixed even $k=2m\ge4$, each indecomposable tuple in a dyadic box admits an order with
\[
\sum_i\ell_i\le m-1/16+O_k(1/\log h).
\]
\end{lemma}
\begin{proof}
The reversal invariant also gives the exact equality
\begin{equation}\label{eq:revsum}
\ell_i(\pi)+\ell_i(\bar\pi)=s_i-\min(s_i,c_i(\pi),c_i(\bar\pi)).
\end{equation}
Write $a=\min_i s_i$. As in Lemma~\ref{lem:allorder}, the two smallest scale exponents differ by at most $\log_h(2k)$, for every value of $a$. Since all $s_j\le1$,
\begin{equation}\label{eq:scalesum}
\sum_{j=1}^k s_j\le 2m-2+2a+\log_h(2k).
\end{equation}
Put $b=a-\log_h k$. If $b\le0$, then \eqref{eq:revsum}, \eqref{eq:scalesum} and the fact that one of two reversed orders carries at most half the total loss give an order with loss at most $m-1+a+O_k(1/\log h)=m-1+O_k(1/\log h)$.

Now assume $b>0$, and put $x_i=\sum_{I\ni i}z_I$ and $M_i=\max_{j\ne i}z_{\{i,j\}}$. We claim that $x_i-M_i\ge b/2$ for some $i$. Suppose not. Since $x_i=\log_h r_i\ge s_i\ge a\ge b$, every vertex $i$ then has a pair atom $\{i,j_i\}$ of weight $M_i>x_i-b/2\ge b/2$; we call it the dominant pair of $i$. It is unique, since a second pair atom of weight $M_i$ would be part of the residual mass $x_i-M_i<b/2$. The relation is mutual: if $\{i,j\}$ is the dominant pair of $i$ but not of $j$, then the atom $\{i,j\}$, of weight $M_i>b/2$, is contained in the residual mass $x_j-M_j<b/2$ of $j$, which is impossible. Hence the dominant pairs partition the vertices into two-element sets. Let $U=\{i,j\}$ be one of them; it is a proper subset since $k\ge4$. Every atom crossing $U$ other than $\{i,j\}$ itself is counted in $x_i-M_i$ or in $x_j-M_j$, so $\log_h G_U\le (x_i-M_i)+(x_j-M_j)<b$. This contradicts \eqref{eq:cut}, which gives $\log_h G_U\ge b_U-\log_h k\ge b$.

Fix the claimed vertex $i$. Independently assign each other vertex to the part before or after $i$ with probability $1/2$; order each part by index. Let $X$ and $Y$ be the total atom masses at $i$ having a vertex after and before $i$, respectively. Then $c_i(\pi)\ge X$, $c_i(\bar\pi)\ge Y$, and $X,Y\le x_i$. For any ordered pair of atoms containing $i$, one can choose distinct other vertices in the respective atoms except when both are the very same two-element atom. The probability that the chosen vertices fall on opposite specified sides is $1/4$. Consequently
\[
\mathbb E(XY)\ge\frac14\left(x_i^2-\sum_{j\ne i}z_{\{i,j\}}^2\right)
\ge\frac{x_i(x_i-M_i)}4.
\]
Since $\min(X,Y)\ge XY/x_i$, some assignment has both masses at least $b/8$. As $b/8\le s_i$, the term of \eqref{eq:revsum} at $i$ is at most $s_i-b/8$, and the other terms are at most $s_j$. By \eqref{eq:scalesum},
\[
\sum_j\bigl(\ell_j(\pi)+\ell_j(\bar\pi)\bigr)\le 2m-2+2a-\frac b8+\log_h(2k)
=2m-2+\frac{15a}8+O_k\Bigl(\frac1{\log h}\Bigr).
\]
One of the two opposite orders therefore has loss at most $m-1+15a/16+O_k(1/\log h)\le m-1/16+O_k(1/\log h)$, since $a\le1$. In both cases the assertion follows.
\end{proof}

\begin{proof}[Proof of \eqref{eq:high}]
For odd $k$, use Lemma~\ref{lem:allorder} and round the first $k-1$ losses upwards to multiples of $\tau_k/(2k)$. Retain the exact final loss $s_{v_k}$. The total of the rounded bounds and the exact final loss is at most $\lfloor k/2\rfloor-1/(4k^2)$. For even $k$, use Lemma~\ref{lem:evenorder}, rounding the first $k-1$ losses upwards in steps $\varepsilon/(4k)$ (replace $\varepsilon$ by $\min(\varepsilon,1)$ if necessary) and again retaining $s_{v_k}$. The $O_k(1/\log h)$ contribution costs only a constant factor. In each box the number of rounded vectors and orders depends at most on $k$ and the even-order rounding parameter. It is independent of $h$. The rounded bounds $u_i$ imply $D_iF_i^2\ge h^{s_i-u_i}$ at all earlier vertices. Apply Lemma~\ref{lem:threshold} in each class with a sufficiently small exponent, and sum over the $O_k((\log h)^k)$ boxes. This proves \eqref{eq:high}; bounded $h$ is absorbed in the implied constant as there are finitely many admissible $q$.
\end{proof}

\section{Moments and their dominant partitions}\label{sec:moments}
Fix an integer $J\ge4$; all estimates in this section concern orders at most $J$. For now let $q$ be any squarefree modulus with $p\mid q$ implying $p\le h^C$, and write $L=q/\ph(q)$. Choose $n$ uniformly modulo $q$, and set
\[
Y_d=L\,1_{(n+d,q)=1}-1,\qquad Z=\sum_{d=1}^hY_d,\qquad V_j=\E Z^j.
\]
In particular $V_0=1$, $V_1=0$. The finite Fourier expansion is
\begin{equation}\label{eq:fourier}
Z(n)=\sum_{\alpha\in\mathcal A_q}c_h(\alpha)e(n\alpha).
\end{equation}
At each prime $p\mid q$, the function $p/(p-1)1_{p\nmid n+d}$ has constant Fourier coefficient $1$ and coefficient $-e(ad/p)/(p-1)$ for nonzero $a\bmod p$. Multiplying over $p\mid q$, subtracting the constant coefficient and summing over $d$ gives \eqref{eq:fourier}. Orthogonality expresses $V_j$ as the sum of $\prod_i c_h(\alpha_i)$ over all ordered $j$-tuples with zero total sum modulo $1$. As $c_h(-\alpha)=\overline{c_h(\alpha)}$, the absolute mass of a zero pair equals $V_2$.

The elementary bound $|E_h(\alpha)|\ll\min(h,\|\alpha\|^{-1})$ and reducedness give $\|c_h\|_\infty\ll L\ll_C\log h$. Summing this bound squared over residues $a\bmod r$, using $1\le |a|_r\le r/2$ and splitting at $r/h$ if $r>h$, gives
\[
\sum_{(a,r)=1}|E_h(a/r)|^2\ll r^2\min(1,h/r)\qquad(r>1).
\]
Consequently
\begin{equation}\label{eq:variance}
V_2\ll h\sum_{r\mid q}\frac1r\left(\frac r{\ph(r)}\right)^2
=h\prod_{p\mid q}\left(1+\frac{p}{(p-1)^2}\right)\ll_C h\log h.
\end{equation}
Every zero triple of nonzero frequencies is indecomposable, so $|V_3|\le N_3(h;q)\ll_{C,\varepsilon}h^{1+\varepsilon}$.
For a fixed maximal degree $J\ge4$, define
\[
\eta=\eta(J)=\begin{cases}1/12,&J\le6,\\1/(4J^2),&J\ge7,\end{cases}\qquad
\xi=\xi(J)=\begin{cases}2/3,&J\le5,\\17/60,&6\le J\le7,\\1/16,&J\ge8.\end{cases}
\]
Write $w(j)=\lfloor j/2\rfloor$ and $d(j)=\xi$ for even $j$, $d(j)=\eta$ for odd $j$. In particular $0<\eta\le\xi<1$. Theorem~\ref{thm:spectral} gives $N_j(h;q)\ll h^{w(j)-d(j)+\varepsilon}$ for $4\le j\le J$.

\begin{lemma}[Moment factorization]\label{lem:moments}
For $4\le j\le J$, uniformly in the above moduli, the moments satisfy
\begin{align}
V_{2m}&=\frac{(2m)!}{2^m m!}V_2^m+O_{J,C,\varepsilon}(h^{m-\xi+\varepsilon}),\label{eq:evenmom}\\
V_{2m+1}&=\frac{(2m+1)!}{3!2^{m-1}(m-1)!}V_3 V_2^{m-1}
+O_{J,C,\varepsilon}(h^{m-\eta+\varepsilon}).\label{eq:oddmom}
\end{align}
\end{lemma}
\begin{proof}
Every zero-sum tuple of nonzero frequencies admits a partition into indecomposable zero-sum blocks, by choosing a minimal nonempty zero subsum and repeating on its complement. There are no singleton blocks. For each fixed partition into blocks of sizes $b_1,\ldots,b_t$, the total absolute mass of tuples which are indecomposable on every block factors as $\prod_\nu N_{b_\nu}(h;q)$, with $N_2=V_2$. This equality follows because the constraints and weights on distinct labeled blocks involve disjoint coordinates, with no restriction that frequencies in distinct blocks be different. The inequality $\sum_\nu w(b_\nu)\le w(j)$ follows by adding floors. For an odd total degree, a block of size at least four yields a saving at least $\eta$. For an even total degree, either there are at least two odd blocks (so the sum of their floors is at most $w(j)-1$), or every block is even, in which case a block of size at least four yields the saving $\xi$. If all sizes are two or three and there are $b$ triple blocks, the sum of the floors is $(j-b)/2$. For even $j$, the only nonsaving pattern has $b=0$; for odd $j$, it has $b=1$. Every other such pattern saves at least one power of $h$. Apply the block bounds with sufficiently small exponents, depending on $J$, to absorb all logarithmic factors. Summing the finitely many nondominant partitions gives $O(h^{w(j)-d(j)+\varepsilon})$ in absolute mass.

It remains to control multiple counting of dominant partitions. In a dominant even partition, all blocks are zero pairs. For two distinct pairings there exists a vertex whose partners differ. Its two partners then have equal frequencies and belong to distinct blocks of the first pairing. The frequencies of those two blocks are determined by a single frequency up to sign. Their combined absolute mass is bounded by $\sum_\alpha|c_h(\alpha)|^4\le\|c_h\|_\infty^2 V_2$. All other pairs can be summed independently. This gives $O(h^{m-1+\varepsilon})$ for each such intersection, by \eqref{eq:variance}.

In odd order, if two dominant partitions have the same triple but different pairings on the remaining vertices, the preceding pair argument applies with the additional factor $N_3(h;q)$. If their triples differ, choose a vertex in the first triple but not the second. Its partner in the second partition must lie outside the first triple: two opposite frequencies inside a zero triple would force the remaining frequency to be zero. After fixing the first triple, this partner's frequency and its partner in the first partition are both fixed. Thus one of the first partition's pair factors is bounded by $\|c_h\|_\infty^2$ instead of $V_2$. The total mass of this intersection is at most
\[
N_3(h;q)\|c_h\|_\infty^2 V_2^{m-2}\ll h^{m-1+\varepsilon}.
\]
Here $m\ge2$; for the same-triple distinct-pairing case there must be at least two pairs. All intersections are bounded by summing over one of finitely many pairs of partitions. For any tuple belonging to $r\ge2$ dominant partitions, its excess multiplicity $r-1$ is at most $\binom r2$. Hence replacing the union of dominant classes by the sum of their signed masses incurs at most these absolute intersection bounds. Tuples belonging to no dominant partition are bounded by the nondominant classes above, regardless of whether some nondominant classes also contain dominant tuples.

Finally each fixed all-pair partition contributes the signed product $V_2^m$, and each partition with one triple and $m-1$ pairs contributes $V_3 V_2^{m-1}$. The respective counts are $(2m)!/(2^m m!)$ and $(2m+1)!/(3!2^{m-1}(m-1)!)$. This proves both formulas.
\end{proof}

\section{Formal power series and the singular series}
All formal series below are taken modulo $t^{J+1}$, with $w(j)$, $d(j)$, $\xi$ and $\eta$ as above. For a coefficient indexed by degree $j$, write $[t^j]$. We will use the following elementary stability principle.

\begin{lemma}[Parity-filtered error stability]\label{lem:filter}
The functions $w(j)$ and $d(j)$ are used for all degrees $0\le j\le J$; in particular $w(0)=w(1)=0$, $d(0)=\xi$ and $d(1)=\eta$. Every series to which the saving bounds are applied below vanishes in degrees $0$ and $1$, so those bounds are trivially satisfied there. Suppose that two truncated series have coefficient bounds $O_\varepsilon(h^{w(j)+\varepsilon})$ at degree $j$ for every $\varepsilon>0$. Their product has the same bounds. If one factor has all coefficients $O_\varepsilon(h^{w(j)-d(j)+\varepsilon})$, the product retains this saving. A series with constant coefficient $1$ and the first type of bounds has an inverse of the first type. If $P$ has constant coefficient $1$, $E$ has zero constant coefficient and satisfies the saving bounds, then $\log(P+E)-\log P$ retains the saving, provided $P$ satisfies the first type. Analogously, if $A,B$ have zero constant coefficient and satisfy the first type, and $B$ has the saving, then $\exp(A+B)-\exp A$ has the saving.
\end{lemma}
\begin{proof}
For any degrees $j_1+\cdots+j_r=j$, $\sum w(j_i)=(j-\#\{i:j_i\text{ odd}\})/2$. In an even degree, a term containing an odd-degree factor must contain at least two, saving one full power of $h$ even before using any error bound. If all degrees are even, an error factor saves $\xi$. In an odd degree every error factor saves at least $\eta$. Hence the product preserves the parity-dependent bounds. Allocate the given $\varepsilon$ among at most $J+1$ factors in each finite expansion. Inversion of $1+Q$ with $Q(0)=0$ is the finite geometric series. The logarithm identity $\log(P+E)-\log P=\log(1+P^{-1}E)$ holds in the truncated formal algebra; each nonzero term contains a saving factor. The corresponding exponential identity is $\exp A(\exp B-1)$. Again every term of the difference has a saving factor. These operations are finite, so no analytic convergence or uniform radius of convergence is needed.
\end{proof}

\begin{lemma}[Higher cumulants]\label{lem:allcum}
Writing $\log\E e^{tZ}=\sum_{j=2}^J\kappa_j(Z)t^j/j!$ modulo $t^{J+1}$, we have $\kappa_2=V_2$, $\kappa_3=V_3$, and
\[
\kappa_j(Z)\ll_{J,C,\varepsilon} h^{w(j)-d(j)+\varepsilon}\qquad(4\le j\le J).
\]
\end{lemma}
\begin{proof}
Put $P(t)=\exp(V_2 t^2/2+V_3 t^3/6)$. Its coefficients through degree three agree exactly with those of $\E e^{tZ}$. For higher degrees, coefficients of $P$ involving $a$ copies of the quadratic and $b$ copies of the cubic term have $2a+3b=j$ and are $O(h^{a+b+\varepsilon})$ by the bounds on $V_2,V_3$. If $j$ is even the dominant term has $b=0$; if odd it has $b=1$. All other terms have $a+b\le w(j)-1$. Lemma~\ref{lem:moments} therefore implies that $E(t)=\E e^{tZ}-P(t)$ satisfies the saving bounds and has zero coefficients through degree three. Apply Lemma~\ref{lem:filter} to $P,E$. The logarithm of $P$ has no higher-degree terms, which proves the assertion.
\end{proof}

\subsection{The exact generating function}
Write $\Sg_q$ for the Euler product restricted to primes dividing $q$, and $R_{j,q}$ for the centered sum defined with $\Sg_q$. Local independence gives $\E\prod_{d\in D}(1+Y_d)=\Sg_q(D)$ for distinct shifts. Inclusion--exclusion gives $\E\prod_{d\in D}Y_d=\Sg_{0,q}(D)$. With $R_{0,q}=1$, $R_{1,q}=0$, and $R_{j,q}=0$ for $j>h$ (an empty sum, since there are no $j$ distinct shifts in $[1,h]$), we have exactly
\[
F(t):=\E\prod_{d=1}^h(1+tY_d)=\sum_{j=0}^h R_{j,q}\frac{t^j}{j!}=\sum_{j=0}^{J} R_{j,q}\frac{t^j}{j!}\pmod{t^{J+1}}.
\]
Set
\[
u(t)=\frac{\log(1+(L-1)t)-\log(1-t)}L,\qquad
v(t)=u(t)+\log(1-t).
\]
The two possible values $Y_d=-1,L-1$ give the identity $\log(1+tY_d)=v(t)+u(t)Y_d$. Since $\E$ is a finite average over residues modulo $q$ and $u(0)=0$, the substitution $s=u(t)$ in $\log\E e^{sZ}$ is legitimate in the truncated formal power series ring $\mathbb R[[t]]/(t^{J+1})$. Hence
\begin{equation}\label{eq:genfun}
\log F(t)=hv(t)+\log\E e^{u(t)Z}
=hv(t)+\sum_{j=2}^J\frac{\kappa_j(Z)}{j!}u(t)^j\pmod {t^{J+1}}.
\end{equation}
The coefficient of $t$ in $u$ is $1$ and in $v$ it is zero; both have zero constant coefficient. At each fixed degree their coefficients are bounded by a fixed power of $L+1\ll_C\log h$. This follows directly by expanding the two logarithms. In particular $[t^j]u^i=0$ for $j<i$; for $j\ge i$ the coefficient is polylogarithmically bounded uniformly for $i,j\le J$.

At degrees two and three, $\log F$ has coefficients $R_{2,q}/2!$, $R_{3,q}/3!$ since $R_{1,q}=0$. They satisfy $O(h^{1+\varepsilon})$ by \eqref{eq:genfun} and the second and third moment estimates. For each $4\le j\le J$, the contributions from $hv$, $\kappa_2$ and $\kappa_3$ to $[t^j]\log F$ are $O(h^{1+\varepsilon})$, which saves at least $d(j)$ against $w(j)$. For $4\le i\le j$, contributions of $\kappa_i$ are $O(h^{w(i)-d(i)+\varepsilon})$ after absorbing powers of $\log h$. If $j$ is even and $i$ odd, $i\le j-1$ so $w(i)\le w(j)-1$; if $i$ is even, it saves $\xi$. For odd $j$ either parity saves at least $\eta$. Thus substitution by $u(t)$ preserves the required error bounds. This proves
\[
\log F(t)=\frac{R_{2,q}t^2}{2!}+\frac{R_{3,q}t^3}{3!}+\Xi(t),
\quad [t^j]\Xi=O(h^{w(j)-d(j)+\varepsilon}),
\]
with $\Xi$ zero through degree three. Lemma~\ref{lem:filter} applied to the exponential shows that $F(t)$ agrees with $\exp(R_{2,q}t^2/2!+R_{3,q}t^3/3!)$ up to the same saving. As in Lemma~\ref{lem:allcum}, all patterns other than all pairs in even degree or one triple and pairs in odd degree are smaller by at least one power. We obtain both structural identities
\begin{align}
R_{2m,q}&=\frac{(2m)!}{2^m m!}R_{2,q}^m+O_{J,C,\varepsilon}(h^{m-\xi+\varepsilon}),\label{eq:evenR}\\
R_{2m+1,q}&=\frac{(2m+1)!}{3!2^{m-1}(m-1)!}R_{3,q}R_{2,q}^{m-1}
+O_{J,C,\varepsilon}(h^{m-\eta+\varepsilon}),\label{eq:oddR}
\end{align}
for degrees at least four and at most $J$.

\subsection{Removing the prime cutoff}\label{sec:cutoff}
Fix $J\ge4$ (the order being estimated) and take $q=\prod_{p\le h^{J+1}}p$. All bounds above apply with $C=J+1$. For every set $D$ of distinct shifts in $[1,h]$ with $|D|\le J$, for every $h\ge3$ each omitted prime $p>h^{J+1}>h$ sees exactly $|D|$ distinct residues. Its Euler factor is $1+O_J(p^{-2})$. The product of omitted factors is therefore $1+O_J(h^{-(J+1)})$ by comparison with the sum of $n^{-2}$ over integers $n>h^{J+1}$. The inequality $0\le\Sg_q(D)\le L^{|D|}$ implies, by the finite subset expansion of the centered series and summation over at most $h^j$ ordered distinct shifts,
\begin{equation}\label{eq:trunc}
R_j(h)-R_{j,q}=O_J(h^{j-J-1}(\log h)^j)\qquad(2\le j\le J).
\end{equation}
The truncated $R_{2,q},R_{3,q}$ are $O_{J,\varepsilon}(h^{1+\varepsilon})$; the same bounds hold for $R_2,R_3$ by \eqref{eq:trunc}. For odd $J=2m+1$, \eqref{eq:trunc} gives $R_3-R_{3,q}=O_J(h^{1-2m}(\log h)^3)$ and $R_2-R_{2,q}=O_J(h^{-2m}(\log h)^2)$, so a telescoping expansion of $R_{3,q}R_{2,q}^{m-1}$ gives a replacement error $O_{J,\varepsilon}(h^{-m+\varepsilon})$. For $J=2m$, $R_2-R_{2,q}=O_J(h^{1-2m}(\log h)^2)$ and the replacement of $R_{2,q}^m$ costs $O_{J,\varepsilon}(h^{-m+\varepsilon})$ as well. Both errors are absorbed by the structural errors because $0<\eta(J)\le\xi(J)<1$. Replacing the left-hand sides of \eqref{eq:oddR} and \eqref{eq:evenR} at the corresponding orders introduces at most $O_J(h^{-1}(\log h)^J)$. This proves \eqref{eq:structural} with $\eta_m=\eta(2m+1)$ and Corollary~\ref{cor:even} with $\xi_m=\xi(2m)$.

Finally, substitute \eqref{eq:R2} and \eqref{eq:R3}. The product has leading coefficient
\[
\frac{(2m+1)!}{3!2^{m-1}(m-1)!}\frac94(-1)^{m-1}
=(-1)^{m-1}\frac{3(2m+1)!}{2^{m+2}(m-1)!}.
\]
The remaining error is as in \eqref{eq:asymptotic}, since one can choose $\varepsilon<\eta_m$. The magnitude of this coefficient is $\frac34(2m+1)m\mu_{2m}$, exactly the coefficient in \cite[Conjecture 1.2, v2]{dlB}. This finishes the proof of Theorem~\ref{thm:main}.

\section{Odd moments of reduced residues for squarefree moduli}\label{sec:reduced}
The fixed-order moment factorization applies even when the prime cutoff is much smaller than the one used to remove it in the main theorem. Keeping all primes through $h$ allows a cancellation in the third-order Euler tail.
\begin{corollary}\label{cor:primorial}
Fix $C\ge1$. For integers $h\ge3$, consider squarefree moduli $q=q(h)$ satisfying
\[
\prod_{p\le h}p\mid q,\qquad p\mid q\ \Longrightarrow\ p\le h^C.
\]
Write $L=q/\ph(q)$ and $\lambda_h=L/\log h$. For $n$ uniform modulo $q$, let $W=\sum_{d=1}^h1_{(n+d,q)=1}-h/L$, and write $V_j(h,q)=\E(LW)^j$. Let $\mathcal B(h)=1+(\log\log h)^{12}$. Uniformly over these moduli,
\begin{align}
V_2(h,q)&=(\lambda_h-1)h\log h+O(h),\label{eq:V2complete}\\
V_3(h,q)&=(\lambda_h-3/2)^2 h(\log h)^2+O_C\bigl(h\log h\,\mathcal B(h)\bigr).\label{eq:V3complete}
\end{align}
For each fixed integer $m\ge1$, uniformly over these moduli as $h\to\infty$,
\begin{align}
\operatorname{Var}(W)&\sim\frac{\lambda_h-1}{\lambda_h^2}\frac h{\log h},\label{eq:varasym}\\
\E W^{2m+1}&\sim\frac{(2m+1)!}{3!\,2^{m-1}(m-1)!}
\frac{(\lambda_h-3/2)^2(\lambda_h-1)^{m-1}}{\lambda_h^{2m+1}}
\left(\frac h{\log h}\right)^m.\label{eq:oddasym}
\end{align}
The equivalences are relative to the displayed expressions, allowing $\lambda_h$ to vary with $h$ and $q$. The scalar $\lambda_h$ is unrelated to the Fourier coefficients $c_h(\alpha)$ of Section~\ref{sec:moments}.
\end{corollary}
For the primorial $q=\prod_{p\le h^C}p$, Mertens' product theorem gives $\lambda_h\to Ce^\gamma$, including at $C=1$. For an example of a nonprimorial modulus with fixed $C>1$, let $p_1<p_2$ be the first two primes greater than $h$. Then $q=p_2\prod_{p\le h}p$ satisfies the hypotheses for large $h$, since $p_2<4h$ by Bertrand's postulate. This $q$ omits $p_1$.
\begin{proof}
Let $S_j$ be the sum of the uncentered full singular series over ordered distinct $j$-tuples in $[1,h]$, and $S_{j,q}$ its analogue with the product restricted to primes dividing $q$. Put $(h)_j=h(h-1)\cdots(h-j+1)$. By the centered expansion, using the vanishing singleton terms,
\[
S_2=(h)_2+R_2,\qquad S_3=(h)_3+3(h-2)R_2+R_3.
\]
The same identities hold for the sums with subscript $q$. Since $(h)_3=(h-2)(h)_2$,
\[
S_3-(h-2)S_2=2(h-2)R_2+R_3.
\]
Every prime omitted from $q$ is greater than $h$, so the shifts in any such tuple occupy distinct classes at each omitted prime. Thus for $j=2,3$,
\[
S_{j,q}=U_j S_j,\qquad
U_j=\prod_{p\nmid q}\frac{(1-1/p)^j}{1-j/p}.
\]
Every omitted prime is at least $5$, so the denominators are bounded away from zero. The identity also holds for tuples with a zero local factor at a prime dividing $q$. With $x=1/p$ the local identities are
\[
\frac{(1-x)^2}{1-2x}=1+x^2+\frac{2x^3}{1-2x},\qquad
\frac{(1-x)^3}{1-3x}=1+3x^2+\frac{8x^3}{1-3x}.
\]
Write $P=\sum_{p\nmid q}p^{-2}=O(h^{-1})$. The cubic remainders sum to $O(h^{-2})$ by comparison with the sum over integers greater than $h$. Each increment $a_p$ above $1$ is nonnegative, with $\sum a_p=O(h^{-1})$. The terms of degree at least two in the product are bounded by $\exp(\sum a_p)-1-\sum a_p=O(h^{-2})$. These estimates are uniform in $q$, and absolute convergence gives
\[
U_2=1+P+E_2,\qquad U_3=1+3P+E_3,\qquad E_2,E_3=O(h^{-2}).
\]
It follows that
\begin{align*}
R_{2,q}-R_2&=(P+E_2)S_2,\\
R_{3,q}-R_3&=3P\bigl(2(h-2)R_2+R_3\bigr)+E_3S_3-3(h-2)E_2S_2.
\end{align*}
The term proportional to $P(h)_3$ cancels. Using \eqref{eq:R2} and \eqref{eq:R3}, we have $S_j=O(h^j)$ for $j=2,3$. The two differences therefore satisfy
\[
R_{2,q}=R_2+O(h),\qquad R_{3,q}=R_3+O(h\log h).
\]
For $Z=LW$, use the variables $Y_d=L1_{(n+d,q)=1}-1$ of Section~\ref{sec:moments}. The identity $Y_d^2=(L-2)Y_d+(L-1)$ and the distinct-shift expansion give
\[
V_2=R_{2,q}+h(L-1),\qquad
V_3=R_{3,q}+3(L-2)R_{2,q}+h(L-2)(L-1).
\]
In the cubic identity the second term comes from triples with exactly two equal indices. The last term comes from triples with all three indices equal. By Mertens' product theorem,
\[
\prod_{p\le h}(1-1/p)^{-1}\le L\le\prod_{p\le h^C}(1-1/p)^{-1}.
\]
Hence $\lambda_h$ is uniformly bounded above and separated from $3/2$ on the positive side for large $h$, since $e^\gamma>3/2$. Substituting \eqref{eq:R2} and \eqref{eq:R3} gives \eqref{eq:V2complete} and \eqref{eq:V3complete}, explicitly
\begin{align*}
V_2&=R_2+h(L-1)+O(h)=(\lambda_h-1)h\log h+O(h),\\
V_3&=R_3+3(L-2)R_2+h(L-2)(L-1)+O(h\log h)\\
&=(\lambda_h-3/2)^2 h(\log h)^2+O_C\bigl(h\log h\,\mathcal B(h)\bigr).
\end{align*}
The lower bounds for the coefficients make the errors uniformly relative $o(1)$. Dividing by $L^2$ or $L^3$ proves the variance statement and the case $m=1$. For $m\ge2$ apply Lemma~\ref{lem:moments} with $J=2m+1$ and $0<\varepsilon<\eta(J)$. The product $V_3V_2^{m-1}$ has uniform order $h^m(\log h)^{m+1}$, so the power-saving error is negligible. Division by $L^{2m+1}$ gives the stated odd-moment formula.
\end{proof}
For the primorial $q_y=\prod_{p\le y}p$ with $y=h^C$ and fixed $0<C<1$, Theorem~1.3(1) and Lemma~1.5 of Gorodetsky~\cite{Gorodetsky} give
\[
\lim_{h\to\infty}\frac{V_2(h,q_y)}{h\log h}=C\int_{1/C}^{\infty}\rho(v)\,\dd v,
\]
where $\rho$ is the Dickman function. Since $\int_0^\infty\rho(v)\,\dd v=e^\gamma$, and $\rho(v)<1$ for $v>1$, this coefficient exceeds $e^\gamma C-1$ for fixed $0<C<1$. The variance formula of Corollary~\ref{cor:primorial} therefore changes in that regime. The fixed-order factorization of Lemma~\ref{lem:moments} still holds in this range with the exact third moment; its evaluation is a separate problem. Proposition~\ref{prop:moving} in Appendix~\ref{app:moving} treats moving cutoffs $h/\log h\le y\le h$.

\section{Scope and dependencies}
The spectral estimates, moment factorization, cumulant bounds and structural identities have been derived within this manuscript. The numerical leading constant uses the known second-order and third-order results \cite{MS,dlB}. For the fifth-order case, $\eta_2=1/12$ yields $R_5=10R_2R_3+O_\varepsilon(h^{23/12+\varepsilon})$. The saving is polynomial for higher odd orders, and is at least $1/16$ for every fixed even order. The reduced-residue consequence applies to the squarefree moduli specified in Corollary~\ref{cor:primorial}. Neither uniformity as the order grows with $h$, nor an unweighted count of rational solutions, nor an unconditional asymptotic for the actual distribution of primes is asserted. The classical CRT and relative-divisor constructions are not claimed as new, and the predicted odd-order factorization is due to de la Bret\`eche \cite{dlB}. The mathematical contribution is the weighted, indecomposable resonance estimate and its application to proving the predicted factorization. Version S5.0 superseded S4.2 \cite{S42} with a polynomial odd-order saving, the even-order saving of at least $1/17$, the sixth-order spectral bound, and the original primorial corollary (for $C>2$). Version S5.1 extends Corollary~\ref{cor:primorial} to $C\ge1$ and to nonprimorial squarefree moduli, states explicitly several ranges and dependencies already used in the proofs of Sections~2--5, and adds the separately stated moving-cutoff result of Appendix~\ref{app:moving}. Version S5.2 makes the following changes. The even-order saving for $m\ge4$ is improved from $1/17$ to $1/16$ by retaining, in Lemma~\ref{lem:evenorder}, the scale bound \eqref{eq:scalesum} in place of $\sum_js_j\le2m$; this changes $\sigma_k$ for even $k\ge8$, $\xi(J)$ for $J\ge8$ and $\xi_m$ for $m\ge4$, and no other exponent. The quantitative estimates used for the completed modulus are now stated and numbered in Corollary~\ref{cor:primorial}. Proposition~\ref{prop:moving} is extended from $y\ge h/(\log h)^A$ with $A<1/2$ to $y\ge h/\log h$. The extension uses the mean bound for $a/\ph(a)$ in place of the bound $a$, and a signed rectangle estimate (Lemma~\ref{lem:rectangle}). The relation to the two arXiv versions of \cite{dlB} is recorded in the remark following Theorem~\ref{thm:main}. Notation collisions have been removed: the scalar $L/\log h$ is now $\lambda_h$, the constant in \eqref{eq:R2} is $A_2$, and the prime-cap exponent in the appendix is $C$. The numbering of theorems, lemmas and corollaries in Sections~1--8 is unchanged, while some equation numbers from Section~5 onwards have shifted. The proofs of Sections~1--7 are otherwise unchanged. The manuscript is a preprint and has not undergone independent expert peer review; a comprehensive priority check of the new quantitative refinements remains necessary.

\section*{Use of generative AI and verification status}
This preprint has not been peer reviewed. It was produced in collaboration with large language models: Gemini (Google), Claude (Anthropic) and ChatGPT (OpenAI). The author contributed the ideas, planned and organized the research and formulated the tasks. The models were used extensively, including for exploratory mathematical reasoning, formulation of lemmas, derivation and checking of proof arguments, literature searches, and preparation of the manuscript. Verification has been carried out by AI-assisted audits only; no human specialist review has yet taken place. The two strengthenings new in S5.2 (Lemma~\ref{lem:evenorder} with saving $1/16$ and Proposition~\ref{prop:moving} down to $y=h/\log h$) were each checked by an AI critic working in a separate context from the session that found them. That check included exact finite replays of the identities \eqref{eq:oneprime}, \eqref{eq:Phiexp} and \eqref{eq:rectid}; such replays verify finite identities only. The replay script and its output are archived with the Zenodo record \href{https://doi.org/10.5281/zenodo.25134158}{10.5281/zenodo.25134158}. AI-assisted checks do not constitute independent mathematical peer review. The author takes full responsibility for the content of this manuscript. Corrections are welcome: \texttt{giedrius@mazeikapartners.lt}.

\appendix
\section{A moving prime cutoff}\label{app:moving}
This appendix extends the constants of Corollary~\ref{cor:primorial} to cutoffs $y$ slightly below $h$, down to $y=h/\log h$. Version S5.1 proved the corresponding statement for $y\ge h/(\log h)^A$ with $A<1/2$. In this appendix, write $H=\log h$, $\Lambda=1+\log\log h$, and $\Lambda(x)=1+\log\log(3x)$ for $x\ge1$. Here $k$ denotes a positive integer divisor, not a moment order, and $\tau(k)$ is the number of divisors of $k$. The proof has been checked by AI-assisted audits only. The rectangle estimate of Lemma~\ref{lem:rectangle} is the step on which independent verification is particularly invited.
\begin{proposition}\label{prop:moving}
Fix $C\ge1$. Suppose $h/\log h\le y\le h$ and $q=q(h)$ is squarefree with
\[
\prod_{p\le y}p\mid q,\qquad p\mid q\ \Longrightarrow\ p\le h^C.
\]
Define $W$, $L$, $\lambda_h$, $V_j(h,q)$ and $\mathcal B(h)$ as in Corollary~\ref{cor:primorial}. Uniformly for these moduli,
\begin{align}
V_2(h,q)&=(\lambda_h-1)hH+O_C(h\Lambda),\label{eq:movingV2}\\
V_3(h,q)&=(\lambda_h-3/2)^2hH^2+O_C\bigl(hH\,\mathcal B(h)\bigr).\label{eq:movingV3}
\end{align}
Consequently the relative asymptotics \eqref{eq:varasym} and \eqref{eq:oddasym} hold throughout this class, for the variance and for each fixed odd moment.
\end{proposition}
For example, the proposition applies to the primorial through $h/\log h$, whose cutoff exponent $1-\log\log h/\log h$ tends to $1$ from below. It also covers $y=\theta h$ and $y=h/(\log h)^A$ for every fixed $0<\theta<1$ and $0\le A\le1$. The third-moment error is the error inherited from \eqref{eq:R3}; no loss beyond it occurs at the endpoint. We do not claim that $y=h/\log h$ is the limit of the method. The proof occupies the rest of this appendix.

\subsection{One prime}
Complete $q$ to $Q$ by adjoining the missing primes in $(y,h]$, one at a time and in any order. At an intermediate modulus $q_*$ write $L_*=q_*/\ph(q_*)$, $I_d=1_{(n+d,q_*)=1}$, $S=\sum_{d=1}^hI_d$, $W_*=S-h/L_*$ and $M_j(q_*)=\E W_*^j$, with $n$ uniform modulo $q_*$. Every such $q_*$, including $q$ and $Q$, is squarefree, contains all primes through $y$ and has prime factors at most $h^C$. Since $\log y\ge H/2$ for large $h$, Mertens' product theorem gives
\begin{equation}\label{eq:Lstar}
\prod_{\ell\le y}(1-1/\ell)^{-1}\le L_*\le\prod_{\ell\le h^C}(1-1/\ell)^{-1},\qquad L_*\asymp_C H,
\end{equation}
uniformly. By \eqref{eq:variance} with the prime cap $h^C$, $M_2(q_*)\ll_C h/H$. By \eqref{eq:evenmom} at order four, $V_4=3V_2^2+O_{C,\varepsilon}(h^{4/3+\varepsilon})$, hence $M_4(q_*)\ll_C h^2/H^2$. These bounds hold at every step of the completion.

Let $p\in(y,h]$ be the next missing prime, so $p\nmid q_*$. Use $n$ uniform modulo $q_*p$. Conditional on $n\bmod q_*$, the Chinese remainder theorem makes the removed class of shifts modulo $p$ uniform. Let $D$ count the existing survivors in that class, $b=1-1/p$, and $\zeta=D-S/p$. Then $\E(\zeta\mid n\bmod q_*)=0$, $L_{q_*p}=L_*/b$ and the new centered count is $bW_*-\zeta$. A distinct pair of survivors is deleted together with probability $1/p$ if its shifts are congruent modulo $p$, and never otherwise. Writing
\[
B_p=\sum_{\substack{1\le u<v\le h\\ p\mid v-u}}I_uI_v,
\]
we therefore have
\begin{equation}\label{eq:oneprime}
\begin{aligned}
\operatorname{Var}(D\mid n\bmod q_*)&=\frac{S+2B_p}{p}-\frac{S^2}{p^2},\\
M_2(q_*p)-b^2M_2(q_*)&=\E\zeta^2,\\
M_3(q_*p)-b^3M_3(q_*)&=3b\,\E\bigl[W_*\operatorname{Var}(D\mid n\bmod q_*)\bigr]-\E\zeta^3 .
\end{aligned}
\end{equation}
The terms containing exactly one factor $\zeta$ vanish by conditional centering.

\smallskip\noindent\textit{The pair factor.} Fix $u<v$ with $v-u=ap$ and put $P_{uv}=\mathbb P(I_uI_v=1)$. The local factor of $L_*^2P_{uv}$ at $\ell\mid q_*$ is $(1-|\{u,v\}\bmod\ell|/\ell)(1-1/\ell)^{-2}$. It is at most $1$ if $\ell\nmid v-u$, and equals $\ell/(\ell-1)$ otherwise. As $p\nmid q_*$, every such exceptional $\ell$ divides $a$. Hence
\begin{equation}\label{eq:pairfactor}
P_{uv}\le L_*^{-2}\frac a{\ph(a)},\qquad
\sum_{a\le X}\frac a{\ph(a)}=\sum_{d\le X}\frac{\mu^2(d)}{\ph(d)}\Bigl\lfloor\frac Xd\Bigr\rfloor\ll X\quad(X\ge1),
\end{equation}
the last bound because $\sum_d\mu^2(d)/(d\ph(d))$ converges. There are at most $h$ pairs for each $a\le h/p$, so $\E B_p\ll h^2/(pL_*^2)$. Since $\E[D^2\mid n\bmod q_*]=(S+2B_p)/p$ and $\E S=h/L_*$,
\begin{equation}\label{eq:zeta2}
\E\zeta^2\le\E D^2\ll_C\frac h{pH}+\frac{h^2}{p^2H^2}.
\end{equation}

\smallskip\noindent\textit{The signed pair covariance.} If $P_{uv}=0$, then $\E[W_*I_uI_v]=0$. Otherwise, by translation invariance, $P_{uv}$ and the conditional law of $(I_{u+t})_t$ given $I_uI_v=1$ depend only on $\Delta=v-u$. Write $P_\Delta=P_{uv}$ and
\[
\Phi_\Delta(t)=L_*\,\E[I_{u+t}\mid I_uI_{u+\Delta}=1],\qquad
T_\Delta=\sum_{u=1}^{h-\Delta}\sum_{d=1}^h\bigl(\Phi_\Delta(d-u)-1\bigr).
\]
Since $\E[W_*\mid I_uI_{u+\Delta}=1]=L_*^{-1}\sum_{d=1}^h(\Phi_\Delta(d-u)-1)$, we have the exact identity
\begin{equation}\label{eq:rectid}
\sum_{u=1}^{h-\Delta}\E[W_*I_uI_{u+\Delta}]=\frac{P_\Delta}{L_*}T_\Delta .
\end{equation}

\begin{lemma}\label{lem:rectangle}
Uniformly for $1\le\Delta<h$ with $P_\Delta\ne0$ and for all intermediate moduli $q_*$, $|T_\Delta|\ll_C hH\Lambda^4$.
\end{lemma}
\begin{proof}
For $\ell\mid q_*$ put $s_\ell=|\{0,\Delta\}\bmod\ell|$, so $1\le s_\ell<\ell$. Given joint survival of $u$ and $u+\Delta$, the forbidden class at $\ell$ is uniform among the $\ell-s_\ell$ classes outside $\{u,u+\Delta\}\bmod\ell$, independently for distinct $\ell$. The shift $u+t$ survives at $\ell$ with probability $1$ if $t\bmod\ell\in\{0,\Delta\}$, and with probability $1-1/(\ell-s_\ell)$ otherwise. Dividing by $1-1/\ell$, the local factors of $\Phi_\Delta$ at $\ell\ge5$ are
\[
\chi_\ell\bigl(1+\theta_\ell1_{t\bmod\ell\in\{0,\Delta\}}\bigr),\qquad
\chi_\ell=\frac{\ell(\ell-s_\ell-1)}{(\ell-1)(\ell-s_\ell)}\in(0,1),\qquad
\theta_\ell=\frac1{\ell-s_\ell-1}.
\]
Keep the factors at $\ell\in\{2,3\}$ in one nonnegative function $\Phi_0$ of period $r_0=\prod_{\ell\mid q_*,\ \ell\le3}\ell\le6$; it has mean $1$ and $\Phi_0\le3$. Put $r'=q_*/r_0$, $\chi=\prod_{\ell\mid r'}\chi_\ell\le1$, and for $k\mid r'$ let $\theta(k)=\prod_{\ell\mid k}\theta_\ell$, $\varrho(k)=\prod_{\ell\mid k}s_\ell$, and $\mathcal J_k(t)$ the indicator that $t\bmod\ell\in\{0,\Delta\}$ for every $\ell\mid k$. Expanding the product,
\begin{equation}\label{eq:Phiexp}
\Phi_\Delta(t)=\chi\,\Phi_0(t)\sum_{k\mid r'}\theta(k)\mathcal J_k(t),\qquad
1=\chi\sum_{k\mid r'}\theta(k)\frac{\varrho(k)}k .
\end{equation}
The second identity follows by averaging the first over a period, since $\Phi_\Delta$ has mean $1$ (each shift survives at $\ell$ with average probability $1-1/\ell$), and by the Chinese remainder theorem.

For all $k\mid r'$,
\begin{equation}\label{eq:weights}
\theta(k)\ll\frac{\Lambda(k)^3}k,\qquad \varrho(k)\le2^{\omega(k)}\le\tau(k),\qquad
\sum_{d\mid k}\frac1d\ll\Lambda(k).
\end{equation}
For the first bound, $k\theta(k)\le\prod_{\ell\mid k}(1-3/\ell)^{-1}$ with $\ell\ge5$. Split the primes at $Z=5+(\log 3k)^2$. The product over $\ell\le Z$ is $O((\log Z)^3)$ by Mertens' product theorem, because $(1-3/\ell)^{-1}(1-1/\ell)^3=1+O(\ell^{-2})$. The logarithm of the product over $\ell>Z$ is $O(\omega(k)/Z)=O(1)$. The last bound in \eqref{eq:weights} follows in the same way from $\sum_{d\mid k}1/d\le\prod_{\ell\mid k}(1-1/\ell)^{-1}$.

For any modulus $s$ and residue $c$, the number of pairs $(u,d)\in[1,h-\Delta]\times[1,h]$ with $d-u\equiv c\bmod s$ is $h(h-\Delta)/s+O(s)$: the residue-class counts of $u$ and of $d$ differ from $(h-\Delta)/s$ and $h/s$ by less than $1$, each error vector sums to zero, so both cross terms vanish and the product of errors contributes at most $s$. By \eqref{eq:Phiexp}, $T_\Delta=\chi\sum_{k\mid r'}\theta(k)\,(\Sigma_k-h(h-\Delta)\varrho(k)/k)$, where $\Sigma_k$ is the sum of $\Phi_0(d-u)\mathcal J_k(d-u)$ over the rectangle. Since $\Phi_0$ sums to $r_0$ over a period and is independent of $\mathcal J_k$ by the Chinese remainder theorem, the count modulo $r_0k$ gives $\Sigma_k=h(h-\Delta)\varrho(k)/k+O(k\varrho(k))$. For $k\le h$ we have $\Lambda(k)\ll\Lambda$, so the total contribution of $k\le h$ is
\[
\ll\sum_{k\le h}\theta(k)k\varrho(k)\ll\Lambda^3\sum_{k\le h}\tau(k)\ll hH\Lambda^3,
\]
using $\sum_{k\le x}\tau(k)\le x(1+\log x)$. The main terms with $k>h$ contribute at most
\[
h^2\sum_{k>h}\frac{\tau(k)\Lambda(k)^3}{k^2}\ll hH\Lambda^3,
\]
on splitting into ranges $2^jh<k\le2^{j+1}h$, where the divisor-sum bound gives a contribution $O(h2^{-j}(H+j)\Lambda(2^{j+1}h)^3)$, summable in $j$.

It remains to bound $\chi\sum_{k>h}\theta(k)\Sigma_k$, a sum of nonnegative terms. At $t=d-u\in\{0,\Delta\}$ the whole sum over $k$ is at most $\Phi_\Delta(t)=L_*$, and each such $t$ occurs at most $h$ times, contributing at most $2hL_*$. For other $t$, both $t$ and $t-\Delta$ are nonzero integers of absolute value less than $h$. If $\mathcal J_k(t)=1$, assign each prime factor of $k$ to one of $t,t-\Delta$ that it divides, choosing $t$ when it divides both. This gives $k=k_1k_2$ with $k_1\mid t$, $k_2\mid t-\Delta$, and $k<h^2$, so $\Lambda(k)\ll\Lambda$. For fixed $t$ the pair $a_1=|t|/k_1$, $a_2=|t-\Delta|/k_2$ determines $k$, and $1/k=a_1a_2/|t(t-\Delta)|$. Consider dyadic ranges $U/2<|t|\le U$ and $V/2<|t-\Delta|\le V$ with $U,V\in\{h,h/2,h/4,\dots\}$. The condition $k>h$ forces $a_1a_2<X=UV/h$, so there is no contribution if $X<1$. For fixed $a_1,a_2$ the congruences $t\equiv0\bmod a_1$ and $t\equiv\Delta\bmod a_2$ are soluble only if $\gcd(a_1,a_2)\mid\Delta$, and then the number of $t$ in the ranges is $O(\min(U,V)\gcd(a_1,a_2)/(a_1a_2)+1)$. For $X\ge1$,
\begin{equation}\label{eq:gcdsum}
\sum_{\substack{a_1a_2\le X\\ \gcd(a_1,a_2)\mid\Delta}}\gcd(a_1,a_2)\ll X\log(2X)\sum_{d\mid\Delta}\frac1d,\qquad
\sum_{a_1a_2\le X}a_1a_2\ll X^2\log(2X),
\end{equation}
by factoring out $d=\gcd(a_1,a_2)$ in the first sum and bounding each product by $X$ in the second. Multiplying the count of $t$ by $\theta(k)\ll\Lambda^3a_1a_2/(UV)$ and using \eqref{eq:weights}, \eqref{eq:gcdsum}, $\Delta<h$ and $X\le h$, the sum of $\theta(k)\mathcal J_k(t)$ over the nonexceptional $t$ in one dyadic range and over $k>h$ is
\[
\ll H\Lambda^4\Bigl(\frac{\min(U,V)}h+\frac{UV}{h^2}\Bigr).
\]
With $U=h2^{-i}$ and $V=h2^{-j}$ these weights are $2^{-\max(i,j)}$ and $2^{-i-j}$, which have bounded sums. Each $t$ occurs at most $h$ times in the rectangle and $\chi\Phi_0\le3$. Adding the exceptional contribution $2hL_*\ll_C hH$ completes the proof.
\end{proof}

For $\Delta=ap$, \eqref{eq:rectid}, \eqref{eq:pairfactor}, Lemma~\ref{lem:rectangle} and \eqref{eq:Lstar} give, after summing over $a\le h/p$ with absolute values taken only for each fixed gap,
\begin{equation}\label{eq:WBp}
|\E[W_*B_p]|\ll_C\sum_{a\le h/p}\frac{a}{\ph(a)}\frac{hH\Lambda^4}{L_*^3}\ll_C\frac{h^2\Lambda^4}{pH^2}.
\end{equation}

\smallskip\noindent\textit{The cubic error.} Write $(D)_j=D(D-1)\cdots(D-j+1)$, so $D^3=D+3(D)_2+(D)_3$, with $\E D=h/(pL_*)$ and $\E(D)_2=2\E B_p/p$. For three distinct shifts $d_1,d_2,d_3$ in one class modulo $p$, the local factor of $L_*^3\,\mathbb P(I_{d_1}I_{d_2}I_{d_3}=1)$ at $\ell\mid q_*$ is at most $1$ if the shifts occupy three classes modulo $\ell$; otherwise it is at most $(1-1/\ell)^{-3}$ and $\ell$ divides $N=\prod_{i<j}|d_i-d_j|\le h^3$. The argument of \eqref{eq:weights} gives $\prod_{\ell\mid N}(1-1/\ell)^{-3}\ll\Lambda^3$. There are $O(h(h/p)^2)$ ordered such triples, and their class is removed with probability $1/p$, independently of the old survival indicators. Hence $\E D^3\ll_C h/(pH)+h^2/(p^2H^2)+h^3\Lambda^3/(p^3H^3)$. As $S/p=\E[D\mid n\bmod q_*]$, conditional Jensen gives $\E(S/p)^3\le\E D^3$, and $|x-y|^3\le x^3+y^3$ for $x,y\ge0$ yields
\begin{equation}\label{eq:zeta3}
\E|\zeta|^3\ll_C\frac h{pH}+\frac{h^2}{p^2H^2}+\frac{h^3\Lambda^3}{p^3H^3}.
\end{equation}

\smallskip\noindent\textit{The other covariance terms.} By \eqref{eq:oneprime}, $\E[W_*\operatorname{Var}(D\mid n\bmod q_*)]=M_2(q_*)/p+2\E[W_*B_p]/p-\E[W_*S^2]/p^2$, using $\E[W_*S]=M_2(q_*)$. Expanding $S=W_*+h/L_*$ and using Cauchy--Schwarz,
\begin{equation}\label{eq:WS2}
|\E[W_*S^2]|\le\frac{2h}{L_*}M_2(q_*)+\sqrt{M_2(q_*)M_4(q_*)}\ll_C\frac{h^2}{H^2}.
\end{equation}
Together with \eqref{eq:zeta2}, \eqref{eq:WBp} and \eqref{eq:zeta3}, the identities \eqref{eq:oneprime} give
\begin{equation}\label{eq:onepbounds}
\begin{aligned}
|M_2(q_*p)-b^2M_2(q_*)|&\ll_C\frac h{pH}+\frac{h^2}{p^2H^2},\\
|M_3(q_*p)-b^3M_3(q_*)|&\ll_C\frac h{pH}+\frac{h^2\Lambda^4}{p^2H^2}+\frac{h^3\Lambda^3}{p^3H^3}.
\end{aligned}
\end{equation}
The implied constants depend only on $C$, for $h$ sufficiently large. They do not depend on the intermediate modulus or on the order in which primes are adjoined.

\subsection{Summation and normalization}
Let $a_0=\prod_{p\mid Q,\ p\nmid q}(1-1/p)=L_q/L_Q$. Partial summation with Chebyshev's bound $\pi(t)\ll t/\log t$ gives
\begin{equation}\label{eq:primesums}
\sum_{y<p\le h}\frac1p\ll\frac1H+\int_y^h\frac{\dd t}{t\log t}\ll\frac{1+\log(h/y)}{H}\ll\frac{\Lambda}H,\qquad
\sum_{p>y}p^{-j}\ll_j\frac{y^{1-j}}{\log y}\quad(j=2,3),
\end{equation}
since $y\ge h/H$ and $\log y\ge H/2$. Iterating \eqref{eq:onepbounds}, with all subsequent multipliers $b^j$ in $[0,1]$, and using $y\ge h/H$,
\begin{align*}
|M_2(Q)-a_0^2M_2(q)|&\ll_C \frac{h\Lambda}{H^2}+\frac{h^2}{H^3y}\ll_C\frac{h\Lambda}{H^2},\\
|M_3(Q)-a_0^3M_3(q)|&\ll_C\frac{h\Lambda}{H^2}+\frac{h^2\Lambda^4}{H^3y}+\frac{h^3\Lambda^3}{H^4y^2}\ll_C\frac{h\Lambda^4}{H^2}.
\end{align*}
Both are $o(h/H)$. An empty set of added primes gives equality. Multiply by $L_Q^j$ and use the exact identity $L_Q^ja_0^j=L_q^j$: the left sides become $|V_j(h,Q)-V_j(h,q)|$, with errors $O_C(h\Lambda)$ for $j=2$ and $O_C(hH\Lambda^4)$ for $j=3$.

The completed modulus $Q$ satisfies the hypotheses of Corollary~\ref{cor:primorial}. By \eqref{eq:V2complete} and \eqref{eq:V3complete} at $Q$, with $\lambda_Q=L_Q/H$,
\[
V_2(h,Q)=(\lambda_Q-1)hH+O(h),\qquad V_3(h,Q)=(\lambda_Q-3/2)^2hH^2+O_C(hH\mathcal B(h)).
\]
By \eqref{eq:primesums}, $0\le1-a_0\le\sum_{y<p\le h}1/p\ll\Lambda/H$, hence $0\le\lambda_Q-\lambda_h=\lambda_Q(1-a_0)\ll_C\Lambda/H$ by \eqref{eq:Lstar}. Replacing $\lambda_Q$ by $\lambda_h$ costs $O_C(h\Lambda)$ in $V_2$ and, since $(\lambda_Q-3/2)^2-(\lambda_h-3/2)^2=(\lambda_Q-\lambda_h)(\lambda_Q+\lambda_h-3)$, $O_C(hH\Lambda)$ in $V_3$. As $\Lambda^4\ll\mathcal B(h)$, this proves \eqref{eq:movingV2} and \eqref{eq:movingV3}.

Mertens' product theorem and $\log y=H-O(\log H)$ give $\lambda_h\ge e^\gamma-o(1)$ uniformly, so $\lambda_h-3/2$ is bounded below by a fixed positive constant for large $h$, and $\lambda_h\ll_C1$. The errors in \eqref{eq:movingV2} and \eqref{eq:movingV3} are therefore uniformly of relative size $O(\Lambda/H)$ and $O(\mathcal B(h)/H)$. Dividing by $L_q^2$ and $L_q^3$ gives the variance and the third moment. For fixed $m\ge2$, Lemma~\ref{lem:moments} with $J=2m+1$ applies to $q$ with its prime cap $h^C$. Its error $O_{m,C,\varepsilon}(h^{m-\eta+\varepsilon})$ is negligible against $V_3V_2^{m-1}\asymp h^mH^{m+1}$ on choosing $0<\varepsilon<\eta$. Dividing by $L_q^{2m+1}$ completes the proof. For bounded $h$ there are only finitely many admissible $q$, so the bounds hold for all $h\ge3$ after enlarging the constants.\hfill$\square$

\smallskip
For $y\ge h/(\log h)^A$ with fixed $A<1$, a shorter route suffices. There one may replace \eqref{eq:WBp} by the direct bound $|\E[W_*B_p]|\ll_C h^2/(pH)$, obtained by bounding each conditional sum $\sum_d(\Phi_\Delta(d-u)-1)$ separately by $O_C(H^2)$, and \eqref{eq:zeta3}, \eqref{eq:WS2} by $\E|\zeta|^3\le(2h/p)\E\zeta^2$ and $|\E[W_*S^2]|\le2hM_2(q_*)$. The resulting errors are $O(hH^A)$ and $O(hH[\mathcal B(h)+H^A])$. At $A=1$ these simpler bounds are of the size of the main terms, and Lemma~\ref{lem:rectangle} is needed.

\end{document}